\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}

\newcommand{\cE}{\mathcal E}
\newcommand{\cP}{\mathcal P}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\title{Changing every resistor by at most a factor $K$}
\author{Chris Ozols}
\date{December 30, 2026}

\begin{document}

\begin{abstract}
A finite connected network of resistors has two terminals $A$ and $B$ and some grounded vertices. A random walk on the network chooses each step with probability proportional to the conductance. Let $p$ be the geometric mean of two probabilities: that the walk from $A$ reaches $B$ before the ground, and that the walk from $B$ reaches $A$ before the ground. In circuit terms, $d=\operatorname{arcosh}(1/p)$ is the image attenuation between $A$ and $B$. We show that if every conductance changes by at most a factor $K$, then $d$ changes by at most a factor $K$, whatever the size and the shape of the network. For example, if $p=1/2$ and every conductance changes by at most a factor $2$, then $p$ stays above $1/7$, and $1/7$ cannot be replaced by a larger number. If every path without repeated vertices from $A$ to $B$ that avoids the ground has at most $N$ edges, then $\sinh(d/(2N))$ changes by at most a factor $K$. Both bounds are sharp. More generally, for a finite family of networks on the same graph, with a given bound for the ratios of the conductances of any two of them, we determine which lists of values of $p$ strictly between $0$ and $1$ are possible for given $N$, and which lists can be approached without a restriction on $N$. For ladder networks the bounds follow quickly from the Schwarz--Pick lemma. We also explain what the result says about competing reactions at equilibrium. The two bounds and their sharpness have been proved formally in Lean~4. The question and the proofs were found by AI systems, as described in the paper.
\end{abstract}

\maketitle

\section{Introduction}

Let $V$ be a finite set, and for $x\ne y$ in $V$ let $c_{xy}=c_{yx}\ge0$ be the conductance of a resistor between $x$ and $y$, where $c_{xy}=0$ means that there is none. Put $c_{xx}=0$. We call $x$ and $y$ adjacent if $c_{xy}>0$, and we always assume that this graph is connected. Let $A\ne B$ be two vertices, the \emph{terminals}, and let $O\subset V\setminus\{A,B\}$ be a set of vertices, the \emph{exits}. The random walk on the network jumps from $x$ to $y$ with probability $c_{xy}/\sum_zc_{xz}$. Let $p_{AB}$ be the probability that the walk from $A$ visits $B$ before $O$, define $p_{BA}$ in the same way, and put
\begin{equation}\label{eq:pd}
p=\sqrt{p_{AB}\,p_{BA}}\in[0,1],\qquad d=\arcosh(1/p)=\log\frac{1+\sqrt{1-p^2}}p\in[0,\infty],
\end{equation}
where $d=\infty$ if $p=0$. We call $d$ the \emph{attenuation} between $A$ and $B$.

This is the usual term for circuits. Connect the exits to ground, and let $0<p<1$. There are resistances $R_A$ and $R_B$, the image resistances, with the following property. If $B$ is connected to ground through $R_B$, then the resistance between $A$ and ground is $R_A$, and of the power that enters at $A$ the fraction $e^{-2d}$ arrives in $R_B$. The same holds with $A$ and $B$ exchanged. So $d$ is the image attenuation in nepers (Remark~\ref{rem:image}), and $20d/\log10\approx8.69\,d$ is its value in decibels.

We ask how much $p$ can change if every conductance changes by at most a factor $K$. One meets this question for resistors with tolerances, for random walks whose jump rates are known only roughly, and when one compares several isotopic versions of a substance in the same reaction network (Section~\ref{sec:chem}). Effective conductances are stable: by Rayleigh's monotonicity law~\cite[Section~1.4]{DS84} they also change by at most a factor $K$. The probabilities $p_{AB}$ and $p$ are not stable in this sense. If the walk can leave at every step of a long path, then small changes accumulate, and for every $K>1$ the probability can drop by an arbitrarily large factor (Corollary~\ref{cor:sharp}). We show that $d$ is as stable as an effective conductance.

\begin{theorem}\label{thm:main}
Let $K\ge1$, and let $c$ and $c'$ be conductances on the same set $V$ with the same terminals and exits such that
\begin{equation}\label{eq:ratio}
K^{-1}c_{xy}\le c'_{xy}\le Kc_{xy}\qquad\text{for all }x\ne y .
\end{equation}
Let $d$ and $d'$ be the attenuations.
\begin{enumerate}
\item[(a)] We have $K^{-1}d\le d'\le Kd$.
\item[(b)] Let $N\ge1$ be an integer such that every simple path from $A$ to $B$ that avoids $O$ has at most $N$ edges. Then
\[
K^{-1}\sinh\frac d{2N}\le\sinh\frac{d'}{2N}\le K\sinh\frac d{2N}.
\]
\end{enumerate}
\end{theorem}

A simple path is a path without repeated vertices, and we use the conventions $K\cdot\infty=\infty$ and $\sinh\infty=\infty$. In terms of $p$, part~(a) says that $p'\ge1/\cosh(K\arcosh(1/p))$. For $K=2$ this is
\[
p'\ge\frac{p^2}{2-p^2} .
\]
So if $p=\frac12$ and no conductance changes by more than a factor $2$, then $p'\ge\frac17$. In the other direction, $\cosh(d/2)=\sqrt{3/2}$ gives $p'\le\sqrt{2/3}\approx0.816$. For small $p$ the lower bound for $p'$ is close to $2^{1-K}p^K$.

The second theorem says that nothing better is true, also for more than two networks. Let $I$ be a nonempty finite set and let $K_{ij}=K_{ji}\ge1$ be given for $i,j\in I$. Consider conductances $c^i$, $i\in I$, on the same finite set $V$, with the same terminals and exits, such that
\begin{equation}\label{eq:family}
c^j_{xy}\le K_{ij}\,c^i_{xy}\qquad\text{for all }i,j\in I\text{ and }x\ne y .
\end{equation}
Let $\cP\subset[0,1]^I$ be the set of all vectors $(p_i)_{i\in I}$ that arise in this way, for all choices of $V$, $A$, $B$, $O$ and $c^i$, and let $\cP_N$ be the set of those that arise from networks that satisfy the condition on simple paths in Theorem~\ref{thm:main}(b). We write $d_i=\arcosh(1/p_i)$.

\begin{theorem}\label{thm:list}
{\rm(a)} Let $N\ge1$ be an integer. A vector $(p_i)$ with $0<p_i<1$ for all $i$ belongs to $\cP_N$ if and only if
\[
\sinh\frac{d_j}{2N}\le K_{ij}\sinh\frac{d_i}{2N}\qquad\text{for all }i,j\in I .
\]

{\rm(b)} The closure of $\cP$ in $[0,1]^I$ consists of all vectors $(p_i)$ with $d_j\le K_{ij}d_i$ for all $i,j\in I$.
\end{theorem}

For two networks, (a) shows that every value of $d'$ that Theorem~\ref{thm:main}(b) allows for a given $d$ does occur. The vectors $(0,\dots,0)$ and $(1,\dots,1)$ belong to every $\cP_N$: take a path $A,G,B$ with $O=\{G\}$, or a single edge $AB$ with $O=\emptyset$. By Lemma~\ref{lem:p}(ii) they are the only vectors in $\cP$ with an entry $0$ or $1$. The other networks that we use in the proof are ladders with one exit.

\begin{corollary}\label{cor:sharp}
Let $K\ge1$ and $0<p<1$. The infimum of $p'$ over all pairs of networks as in Theorem~\ref{thm:main} for which the first one has the given value $p$ is $1/\cosh(K\arcosh(1/p))$. If $K>1$, the infimum is not attained.
\end{corollary}

So for $K=2$ and $p=\frac12$ all values of $p'$ are larger than $\frac17$, and $\frac17$ is the best bound. If $K>1$ and $p\to0$, then $p'/p$ can be arbitrarily small.

\begin{remark}\label{rem:scale}
The value of $p$ does not change if all conductances are multiplied by the same constant. So if the two networks have the same graph and $0<l\le c'_{xy}/c_{xy}\le u$ for all adjacent $x,y$, then the inequalities in Theorem~\ref{thm:main} hold with $K=\sqrt{u/l}$. For example, if every resistance in a network is within $5$ percent of its nominal value, then $K=\sqrt{1.05/0.95}<1.052$. So the attenuation is within $5.2$ percent of its nominal value, however large the network is.
\end{remark}

\begin{remark}\label{rem:onesided}
The mean of the two directions in~\eqref{eq:pd} is needed. Let $V=\{A,B,x,G\}$, $O=\{G\}$, and
\[
(c_{AB},c_{Ax},c_{xB},c_{xG})=(9,1,9,1),\qquad (c'_{AB},c'_{Ax},c'_{xB},c'_{xG})=(18,\tfrac12,18,\tfrac12),
\]
so that $K=2$. Then $p_{AB}=\frac{108}{109}$ and $p'_{AB}=\frac{1404}{1405}$, but $\arcosh\frac{109}{108}\approx0.136$ is more than three times $\arcosh\frac{1405}{1404}\approx0.038$.
\end{remark}

\subsection*{What was known}
Some special cases and weaker forms of Theorem~\ref{thm:main} are known or follow quickly from known results.

\emph{One section.} Let $O=\{G\}$, and let there be only a resistance $R$ between $A$ and $B$ and equal resistances $S$ from $A$ and from $B$ to $G$. Then $1/p=1+R/S$ and $\sinh^2(d/2)=R/(2S)$. Since $R/S$ changes by at most a factor $K^2$, Theorem~\ref{thm:main}(b) with $N=1$ is immediate for this network. The differential form of this was given by Keroes in 1948~\cite[eq.~(6)]{Ker48}. In our notation it says that $\mathrm d\theta=-\tanh(\theta/2)\,\mathrm d\log(Z_M/Z_N)$ for a symmetric $\Pi$ or T section with attenuation $\theta$ that is built from two half sections with series resistance $Z_N$ and shunt resistance $Z_M$. For attenuator pads, Scott~\cite{Sco66} states for audio frequencies the rule of thumb that resistors with an accuracy of $5$ percent give the attenuation within $5$ percent.

\emph{Ladders.} For ladder networks Theorem~\ref{thm:main} follows in a few lines from the Schwarz--Pick lemma. We give this argument in Remark~\ref{rem:ladder}. It breaks down for general graphs.

\emph{A weaker bound for all networks.} The number $p$ is the cosine of an angle in an inner product that is defined by the energy, and by the Dirichlet principle this inner product changes by at most a factor $K$. The generalized Wielandt inequality in the form of Lin and Sinnamon~\cite[Theorem~2.4]{LS12} then gives
\begin{equation}\label{eq:wielandt}
\tanh(d'/2)\le K\tanh(d/2),
\end{equation}
see Remark~\ref{rem:wielandt}. This is weaker than $d'\le Kd$, because $\tanh(Ks)\le K\tanh s$ for $s\ge0$, and it says nothing if the right side is at least $1$. This happens for $p=\frac12$ and $K=2$.

\emph{Sums of sensitivities.} Swamy, Bhushan and Thulasiraman~\cite[Table~I]{SBT72} proved in 1972 that a positive voltage ratio $T$ between two ports of a network of resistors satisfies $\sum_e|\partial\log T/\partial\log c_e|\le\sqrt{G_{11}R_{22}}/T$, where $e$ runs over the resistors, $G_{11}$ is the conductance at the driven port with the other port open, and $R_{22}$ is the resistance at the other port with the driven port short-circuited. Let $0<p<1$. In our notation $T$ is $p_{AB}$ or $p_{BA}$, and in both cases the right side is $\sinh d$. So the sum for $p$ is also at most $\sinh d$, and integration gives
\[
|\arccos p'-\arccos p|\le\log K .
\]
This is weaker than~\eqref{eq:wielandt}. For small changes the three bounds are easy to compare: the sum $\sum_e|\partial d/\partial\log c_e|$ is at most $\cosh d$ by~\cite{SBT72}, at most $\sinh d$ by~\eqref{eq:wielandt}, and at most $d$ by Theorem~\ref{thm:main}(a).

\emph{Other perturbation bounds.} Many bounds for related quantities depend on the size of the network. If a positive parameter multiplies some of the rates of a finite irreducible Markov chain, then the logarithmic derivative of the ratio of the steady-state averages of two fixed nonnegative observables, neither of them identically zero, is in absolute value at most the number of states that such a rate leaves~\cite[(12)]{OH23}. Entrywise bounds for inverses of diagonally dominant matrices are given in~\cite{AXY02,DDY14}, and the constant in~\cite[Theorem~3.1]{DDY14} grows with the size of the matrix. The logarithmic derivative of a mean first-passage time with respect to a single rate is at most $1$ in absolute value~\cite{LB26}. These results do not assume that the chain is reversible or that the matrix is symmetric. Our proof of Theorem~\ref{thm:main} uses $c_{xy}=c_{yx}$ throughout.

\subsection*{Limits of the result}
The networks consist of resistors, so inductors, capacitors and complex impedances are not covered, and neither are random walks that are not reversible. The two networks have the same graph, because by~\eqref{eq:ratio} no edge can appear or disappear. Theorem~\ref{thm:list} describes the possible values of $p$ for one pair of terminals. It does not say which values are possible for several pairs at the same time, or for the three numbers $a$, $b$ and $g$ in Section~\ref{sec:prelim}. Remark~\ref{rem:onesided} shows that the bound fails for $p_{AB}$ alone.

\section{Preliminaries}\label{sec:prelim}

For functions $f,h\colon V\to\R$ let
\[
Lf(x)=\sum_yc_{xy}(f(x)-f(y)),\qquad \cE(f,h)=\sum_{xy}c_{xy}(f(x)-f(y))(h(x)-h(y)),
\]
where the second sum is over all unordered pairs of adjacent vertices. Then
\begin{equation}\label{eq:green}
\cE(f,h)=\sum_xf(x)\,Lh(x)=\sum_xh(x)\,Lf(x).
\end{equation}
Let $T=\{A,B\}\cup O$. We call $f$ \emph{harmonic} at $x$ if $Lf(x)=0$. If $f$ vanishes on a nonempty set $T'$ and is harmonic outside $T'$, then $\cE(f,f)=0$ by~\eqref{eq:green}, so $f$ is constant, because the graph is connected, and $f=0$. It follows by linear algebra that every function on $T'$ has exactly one extension to $V$ that is harmonic outside $T'$. We use this for $T'=T$, unless we say otherwise.

Let $h_A$ be the function that is harmonic outside $T$ and equal to $1$ at $A$ and $0$ on $T\setminus\{A\}$, and define $h_B$ in the same way. By conditioning on the first jump we see that $h_A(x)$ is the probability that $A$ is the first vertex in $T$ that the walk from $x$ visits. In particular $h_A\ge0$, and $h_A(x)>0$ if and only if there is a path from $x$ to $A$ that has no vertex in $T$ except for its endpoint $A$. Put
\begin{gather*}
a=Lh_A(A)=\cE(h_A,h_A),\qquad b=Lh_B(B)=\cE(h_B,h_B),\\
g=-Lh_B(A)=-\cE(h_A,h_B)=-Lh_A(B).
\end{gather*}
Then $a,b>0$ and $g=\sum_yc_{Ay}h_B(y)\ge0$. A function $f$ that vanishes on $O$ and is harmonic outside $T$ is equal to $f(A)h_A+f(B)h_B$. So it satisfies
\begin{equation}\label{eq:currents}
Lf(A)=a\,f(A)-g\,f(B),\qquad Lf(B)=b\,f(B)-g\,f(A),
\end{equation}
and if $h$ is another function of this kind, then
\begin{equation}\label{eq:form}
\cE(f,h)=a\,f(A)h(A)+b\,f(B)h(B)-g\,\bigl(f(A)h(B)+f(B)h(A)\bigr).
\end{equation}

\begin{lemma}\label{lem:p}
{\rm(i)} We have $p_{AB}=g/a$ and $p_{BA}=g/b$, so $p=g/\sqrt{ab}$.

{\rm(ii)} We have $p=0$ if and only if every path from $A$ to $B$ meets $O$, and $p=1$ if and only if $O=\emptyset$. In particular, whether $p$ is $0$ or $1$ does not depend on the values of the positive conductances.
\end{lemma}

\begin{proof}
(i) Let $\varphi(x)$ be the probability that the walk from $x$ visits $B$ before $O$. Then $\varphi(B)=1$, $\varphi=0$ on $O$, and $\varphi$ is harmonic at $A$ and outside $T$. So $0=L\varphi(A)=a\,\varphi(A)-g$ by~\eqref{eq:currents}, and $p_{AB}=\varphi(A)=g/a$. The other formula follows by symmetry.

(ii) By the formula for $g$, we have $g>0$ if and only if $A$ is adjacent to a vertex $y$ with $h_B(y)>0$. This means that there is a path from $A$ to $B$ that avoids $O$, because such a path can be chosen to be simple. By the Cauchy--Schwarz inequality for $\cE$, $g\le\sqrt{ab}$, and equality implies that $\cE(f,f)=0$ for a function $f=h_A+sh_B$ with $s\in\R$. Then $f$ is constant. Since $f(A)=1$ and $f=0$ on $O$, this is impossible if $O\ne\emptyset$. If $O=\emptyset$, then $p_{AB}=p_{BA}=1$.
\end{proof}

\begin{remark}\label{rem:image}
Let $0<p<1$ and regard functions as voltages, with the exits at voltage $0$. By~\eqref{eq:currents}, $Lf(A)$ and $Lf(B)$ are the currents that enter the network at $A$ and $B$. Let $u$ be the function that vanishes on $O$, is harmonic outside $T$ and has the values
\[
u(A)=e^{d/2}/\sqrt a,\qquad u(B)=e^{-d/2}/\sqrt b .
\]
Since $p=1/\cosh d$, a short computation with~\eqref{eq:currents} gives
\[
Lu(A)=\sqrt a\,e^{d/2}\tanh d,\qquad -Lu(B)=\sqrt b\,e^{-d/2}\tanh d .
\]
So these are the voltages if a source at $A$ drives the network and $B$ is connected to ground through the resistance $R_B=u(B)/(-Lu(B))=1/(b\tanh d)$. The resistance between $A$ and ground is then $R_A=u(A)/Lu(A)=1/(a\tanh d)$. The power that enters at $A$ is $u(A)Lu(A)=e^d\tanh d$, and the power in $R_B$ is $e^{-d}\tanh d$. By symmetry the same resistances work in the other direction. This proves the statements on image resistances in the introduction.
\end{remark}

\begin{remark}\label{rem:wielandt}
We prove~\eqref{eq:wielandt} for $0<p<1$. By~\eqref{eq:form}, $q(s,t)=as^2+bt^2-2gst$ is the energy $\cE(f,f)$ of the function $f=sh_A+th_B$. This is the smallest energy of all functions with the same values on $T$, since the difference of such a function and $f$ vanishes on $T$ and is therefore orthogonal to $f$ by~\eqref{eq:green}. So the forms $q$ and $q'$ that belong to $c$ and $c'$ satisfy $K^{-1}q\le q'\le Kq$. In the inner product of $q$, the angle $\varphi$ between the vectors $(1,0)$ and $(0,-1)$ has cosine $g/\sqrt{ab}=p$, and $\tan(\varphi/2)=\sqrt{(1-p)/(1+p)}=\tanh(d/2)$. The norms of $q'$ and $q$ have a quotient between $K^{-1/2}$ and $K^{1/2}$, so~\cite[Theorem~2.4]{LS12} gives $\tan(\varphi'/2)\le K\tan(\varphi/2)$, which is~\eqref{eq:wielandt}.
\end{remark}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection*{Reductions}
Part~(a) follows from~(b). Indeed, $N=|V|-1$ satisfies the condition in~(b), and $K\sinh s\le\sinh(Ks)$ for $s\ge0$, because $\sinh$ is convex on $[0,\infty)$ and vanishes at $0$. So $\sinh(d'/(2N))\le\sinh(Kd/(2N))$, that is, $d'\le Kd$, and the other inequality follows by exchanging $c$ and $c'$. For the same reason it is enough to prove the second inequality in~(b).

By~\eqref{eq:ratio} the two networks have the same graph. By Lemma~\ref{lem:p}(ii) we may assume that $0<p<1$, and then the same holds for $c'$. Let $H=\log K$ and
\[
c_{xy}(t)=c_{xy}e^{t\ell_{xy}}\quad(t\in\R),\qquad \ell_{xy}=\log(c'_{xy}/c_{xy})\in[-H,H]
\]
for adjacent $x$ and $y$. Then $c(0)=c$ and $c(1)=c'$. Now $a$, $b$, $g$, $p$ and $d$ are functions of $t$. By Cramer's rule they are smooth, since $0<p<1$ for all $t$ by Lemma~\ref{lem:p}(ii). A dot denotes the derivative with respect to $t$. We show that
\begin{equation}\label{eq:claim}
|\dot d|\le2HN\tanh\frac d{2N}\qquad\text{for }0\le t\le1 .
\end{equation}
Then the derivative of $\log\sinh(d/(2N))$, which is $\dot d/(2N\tanh(d/(2N)))$, has absolute value at most $H$, and integration from $0$ to $1$ gives $\sinh(d'/(2N))\le K\sinh(d/(2N))$.

\subsection*{Step 1. A formula for \texorpdfstring{$\dot d$}{the derivative of d}}
Fix $t$. Let $u$ and $v$ be the functions that vanish on $O$, are harmonic outside $T$ and have the values
\[
u(A)=\frac{e^{d/2}}{\sqrt a},\quad u(B)=\frac{e^{-d/2}}{\sqrt b},\qquad
v(A)=\frac{e^{-d/2}}{\sqrt a},\quad v(B)=\frac{e^{d/2}}{\sqrt b} .
\]
By~\eqref{eq:form} and $p\cosh d=1$,
\begin{equation}\label{eq:zero}
\cE(u,v)=1+1-\frac g{\sqrt{ab}}\,(e^d+e^{-d})=2-2p\cosh d=0 .
\end{equation}
We claim that
\begin{equation}\label{eq:ddot}
2\tanh(d)\,\dot d=\sum_{xy}\ell_{xy}\,c_{xy}(u(x)-u(y))(v(x)-v(y)) .
\end{equation}
To see this, keep the values of $u$ and $v$ on $T$ fixed, and let $u_s$ and $v_s$ be their harmonic extensions for the conductances $c(s)$, with $s$ near $t$. By~\eqref{eq:form} the energy of $u_s$ and $v_s$ for $c(s)$ is
\[
\frac{a(s)}a+\frac{b(s)}b-\frac{2\cosh d}{\sqrt{ab}}\,g(s),
\]
where $a$, $b$ and $d$ without an argument are taken at $t$. Since $\cosh d=\sqrt{ab}/g$, its derivative at $s=t$ is
\[
\frac{\dot a}a+\frac{\dot b}b-\frac{2\dot g}g=-2\,\frac{\dot p}p=2\tanh(d)\,\dot d .
\]
On the other hand, this derivative is the right side of~\eqref{eq:ddot} plus $\cE(\dot u,v)+\cE(u,\dot v)$, where $\dot u$ and $\dot v$ are the derivatives of $u_s$ and $v_s$ at $s=t$. They vanish on $T$, and $Lu=Lv=0$ outside $T$. So $\cE(\dot u,v)=\cE(u,\dot v)=0$ by~\eqref{eq:green}. This proves~\eqref{eq:ddot}.

\subsection*{Step 2. A flow from $A$ to $B$}
Let $W$ be the set of all $x$ with $h_A(x)+h_B(x)>0$. Since $u$ and $v$ are combinations of $h_A$ and $h_B$ with positive coefficients, they are positive on $W$ and vanish outside $W$. Let
\[
r=\sqrt{uv},\qquad z=\tfrac12\log(u/v)\ \text{ on }W,
\]
and $r=0$ outside $W$. So $u=re^z$ and $v=re^{-z}$ on $W$, and $z(A)=d/2$, $z(B)=-d/2$. Let
\[
J(x,y)=\tfrac12c_{xy}\bigl(u(x)v(y)-v(x)u(y)\bigr) .
\]
Then $J(y,x)=-J(x,y)$. If $x,y\in W$, then $J(x,y)=c_{xy}r(x)r(y)\sinh(z(x)-z(y))$, and otherwise $J(x,y)=0$. Moreover
\[
\sum_yJ(x,y)=\tfrac12\bigl(v(x)Lu(x)-u(x)Lv(x)\bigr),
\]
which is $0$ for $x\notin\{A,B\}$. By~\eqref{eq:currents},
\begin{equation}\label{eq:strength}
\sum_yJ(A,y)=\tfrac12g\,\bigl(u(A)v(B)-v(A)u(B)\bigr)=p\sinh d=\tanh d .
\end{equation}
So $J$ is a flow from $A$ to $B$ of strength $\tanh d$.

For adjacent $x,y$ let $s_{xy}=|z(x)-z(y)|$ if $x,y\in W$, and $s_{xy}=0$ otherwise. Since $\cosh s-1=\sinh s\,\tanh(s/2)$,
\begin{align*}
c_{xy}(u(x)-u(y))(v(x)-v(y))&=c_{xy}(r(x)-r(y))^2-2c_{xy}r(x)r(y)(\cosh s_{xy}-1)\\
&=P_{xy}-Q_{xy}
\end{align*}
with
\[
P_{xy}=c_{xy}(r(x)-r(y))^2\ge0,\qquad Q_{xy}=2\,|J(x,y)|\tanh(s_{xy}/2)\ge0 .
\]
By~\eqref{eq:zero}, $\sum P_{xy}=\sum Q_{xy}$. So~\eqref{eq:ddot} and $|\ell_{xy}|\le H$ give
\begin{equation}\label{eq:PQ}
2\tanh(d)\,|\dot d|\le H\sum_{xy}(P_{xy}+Q_{xy})=2H\sum_{xy}Q_{xy}=4H\sum_{xy}|J(x,y)|\tanh(s_{xy}/2) .
\end{equation}

\subsection*{Step 3. Paths}
We decompose $J$ into paths. If $J(x,y)>0$, we say that the step from $x$ to $y$ carries flow. Then $x,y\in W$ and $z(x)>z(y)$, so $z$ decreases along every directed path of such steps, and there are no directed cycles. As long as some step carries flow, choose a directed path of steps that carry flow which cannot be extended at either end. No flow enters its first vertex and some flow leaves it, and at its last vertex it is the other way around. So both are in $\{A,B\}$, and since $z(A)>z(B)$, the path goes from $A$ to $B$. Let $w$ be the smallest flow on its steps, and subtract the flow of strength $w$ along the path from $J$. Afterwards the sums $\sum_yJ(x,y)$ are still $0$ for $x\notin\{A,B\}$, all steps that carry flow did so before, in the same direction, and at least one step no longer carries flow. After finitely many repetitions no flow is left. We have found directed paths $\pi_1,\dots,\pi_m$ from $A$ to $B$ and numbers $w_1,\dots,w_m>0$ such that $|J(x,y)|$ is the sum of the $w_i$ over all $i$ for which $\pi_i$ uses the edge $xy$. By~\eqref{eq:strength}, $\sum w_i=\tanh d$.

The paths $\pi_i$ are simple, and they avoid $O$, since $O\cap W=\emptyset$. So each has at most $N$ edges. The numbers $s_{xy}$ along $\pi_i$ have the sum $z(A)-z(B)=d$. The function $s\mapsto\tanh(s/2)$ is concave on $[0,\infty)$ and vanishes at $0$. By Jensen's inequality, applied to the numbers $s_{xy}$ and additional zeros such that there are $N$ numbers in total, the sum of $\tanh(s_{xy}/2)$ along $\pi_i$ is at most $N\tanh(d/(2N))$. Therefore
\[
\sum_{xy}|J(x,y)|\tanh(s_{xy}/2)=\sum_{i=1}^mw_i\sum_{xy\in\pi_i}\tanh(s_{xy}/2)\le\tanh(d)\,N\tanh\frac d{2N} .
\]
Together with~\eqref{eq:PQ} this gives~\eqref{eq:claim}, because $\tanh d>0$. This completes the proof of Theorem~\ref{thm:main}.\qed

\begin{remark}[Ladders]\label{rem:ladder}
Suppose that $V\setminus O$ consists of the vertices of a path $A=x_0,\dots,x_N=B$ and that the only edges between them are those of the path. For this $N$, Theorem~\ref{thm:main}(b) also follows from the Schwarz--Pick lemma. Let $K>1$ and $0<p<1$, and for $\zeta$ in the strip $S=\{|\im\zeta|<\pi/(2H)\}$ let $c_{xy}(\zeta)=c_{xy}e^{\zeta\ell_{xy}}$. These numbers have positive real parts. So $\sum c_{xy}(\zeta)|f(x)-f(y)|^2$ has positive real part for every nonconstant $f\colon V\to\mathbb C$. As in Section~\ref{sec:prelim}, it follows that $a$, $b$ and $g$ are defined and analytic on $S$, and that $a$, $b$, $a-g^2/b$ and $b-g^2/a$ have positive real parts, since they are values of this sum (for the last two take $f=h_A+(g/b)h_B$ and $f=(g/a)h_A+h_B$). Hence $1-p^2=(a-g^2/b)/a$ is never in $(-\infty,0]$, and it has an analytic root $\sigma$ with $\re\sigma>0$. The function
\[
E=\frac{1-\sigma}{1+\sigma}=\frac{g^2}{ab(1+\sigma)^2}
\]
satisfies $|E|<1$, and $E=e^{-2d}$ for real $\zeta$, where $\sigma=\tanh d$. It has no zeros. Otherwise $g=0$ for some $\zeta\in S$. Then $h_B(x_0)=0$, and $h_B(x_1)=0$ by the formula for $g$. Since $h_B$ is harmonic at $x_1,\dots,x_{N-1}$, we get $h_B(x_N)=0$, a contradiction. So $d$ extends to an analytic function on $S$ with $E=e^{-2d}$ and $\re d>0$.

We also have $|\im d|<N\pi$. To see this, let $u$ be the function that vanishes on $O$, is harmonic outside $T$ and satisfies $u(A)=1$ and $Lu(B)=-b\sigma u(B)$. By~\eqref{eq:currents}, $u(B)=g/(b(1+\sigma))$. We have $\re(b\sigma)>0$, because $b\sigma>0$ for real $\zeta$ and $(b\sigma)^2=b\,(b-g^2/a)$ is never in $(-\infty,0]$. Let $\gamma_k$ be the conductance between $x_k$ and $x_{k+1}$, let $s_k$ be the sum of the conductances between $x_k$ and $O$, and put
\[
Y_{N-1}=s_N+b\sigma,\qquad Y_{k-1}=s_k+\Bigl(\frac1{\gamma_k}+\frac1{Y_k}\Bigr)^{-1}\quad(0<k<N).
\]
These numbers have positive real parts, and $\gamma_k(u(x_k)-u(x_{k+1}))=Y_ku(x_{k+1})$ by induction from $k=N-1$ down to $k=0$. So $u(x_{k+1})/u(x_k)=1/(1+Y_k/\gamma_k)$ is not in $(-\infty,0]$, and $g/(b(1+\sigma))$ is the product of these $N$ quotients. In the same way $g/(a(1+\sigma))$ is a product of $N$ quotients for the other direction. So $-2d$ is the sum of the principal logarithms of $2N$ quotients, since both are analytic on $S$, real for real $\zeta$, and logarithms of $E$.

Consequently $F=\sinh(d/(2N))$ has positive real part on $S$. The map $\zeta\mapsto e^{H\zeta}$ takes $S$ conformally onto the right half-plane, so the Schwarz--Pick lemma gives $|\log(F(1)/F(0))|\le H$, which is~(b).

For other graphs $g$ can have zeros in $S$. An example with $H=1$ is $V=\{A,B,x,G\}$, $O=\{G\}$, $c_{AB}=e^{-\zeta}$, $c_{Ax}=c_{xB}=e^\zeta$, $c_{xG}=2e^{-\zeta}$. Here $g=e^{-\zeta}+e^{2\zeta}/(2e^\zeta+2e^{-\zeta})$ vanishes if $e^{2\zeta}=-1+i$, for example for a $\zeta$ with $\im\zeta=3\pi/8$.
\end{remark}

\section{Proof of Theorem~\ref{thm:list} and Corollary~\ref{cor:sharp}}

\begin{lemma}\label{lem:chain}
Let $n\ge1$ and $q>0$. Let $V=\{x_0,\dots,x_n,G\}$, $A=x_0$, $B=x_n$ and $O=\{G\}$, with the conductances
\[
c_{x_{k-1}x_k}=\frac1{2q}\ (1\le k\le n),\qquad c_{x_kG}=2q\ (0<k<n),\qquad c_{AG}=c_{BG}=q,
\]
and no other edges. Then $\sinh(d/(2n))=q$.
\end{lemma}

\begin{proof}
Let $\delta>0$ be such that $\sinh(\delta/2)=q$. Then $\cosh\delta=1+2q^2$. Put $\varphi(G)=0$ and $\varphi(x_k)=\cosh(k\delta)/\cosh(n\delta)$ for $0\le k\le n$. At $A$ we have
\[
L\varphi(A)=\frac1{2q}\bigl((1+2q^2)\varphi(x_0)-\varphi(x_1)\bigr)=0,
\]
and for $0<k<n$
\[
L\varphi(x_k)=\frac1{2q}\bigl((2+4q^2)\varphi(x_k)-\varphi(x_{k-1})-\varphi(x_{k+1})\bigr)=0,
\]
because $\cosh((k-1)\delta)+\cosh((k+1)\delta)=2\cosh\delta\cosh(k\delta)$. Since also $\varphi(B)=1$, the uniqueness in Section~\ref{sec:prelim} with $T'=\{B,G\}$ shows that $\varphi(x)$ is the probability that the walk from $x$ visits $B$ before $G$. So $p_{AB}=\varphi(A)=1/\cosh(n\delta)$. By symmetry $p_{BA}$ has the same value, and $d=n\delta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:list}]
If the $c^i$ satisfy~\eqref{eq:family}, then $c^i$ and $c^j$ satisfy~\eqref{eq:ratio} with $K=K_{ij}$. So the inequalities in~(a) and~(b) are necessary for vectors in $\cP_N$ and $\cP$ by Theorem~\ref{thm:main}. The set of all vectors in $[0,1]^I$ with $d_j\le K_{ij}d_i$ for all $i,j$ is closed, because $p\mapsto\arcosh(1/p)$ is a homeomorphism from $[0,1]$ to $[0,\infty]$ and multiplication by $K_{ij}$ is continuous on $[0,\infty]$. So it contains the closure of $\cP$.

Conversely, let $q_i>0$ be numbers with $q_j\le K_{ij}q_i$ for all $i,j$. For $i\in I$ take the network in Lemma~\ref{lem:chain} with $q=q_i$ and a fixed $n$. The quotient of the conductances of an edge for $j$ and for $i$ is $q_j/q_i$ or $q_i/q_j$. Both are at most $K_{ij}=K_{ji}$, so~\eqref{eq:family} holds. The only simple path from $A$ to $B$ that avoids $G$ has $n$ edges.

If $(p_i)$ is as in~(a), we take $n=N$ and $q_i=\sinh(d_i/(2N))$. Then the networks have the values $p_i$ by Lemma~\ref{lem:chain}, so $(p_i)\in\cP_N$. This proves~(a).

Let $(p_i)$ satisfy the inequalities in~(b). If $0<p_i<1$ for all $i$, we take $q_i=d_i/(2n)$. By Lemma~\ref{lem:chain} the attenuations of the networks are $2n\arsinh(d_i/(2n))$, and they tend to $d_i$ as $n\to\infty$. So $(p_i)$ is in the closure of $\cP$. If $d_i\in\{0,\infty\}$ for some $i$, then the inequalities $d_j\le K_{ij}d_i$ and $d_i\le K_{ij}d_j$ give $d_j=d_i$ for all $j$. So $(p_i)$ is $(1,\dots,1)$ or $(0,\dots,0)$, and these vectors belong to $\cP$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sharp}]
Let $d=\arcosh(1/p)$. By Theorem~\ref{thm:main}(a), $p'\ge1/\cosh(Kd)$. Take two networks as in Lemma~\ref{lem:chain}, with $q=\sinh(d/(2n))$ for the first and $Kq$ for the second. They satisfy~\eqref{eq:ratio}, the first one has the given value $p$, and
\begin{equation}\label{eq:dn}
d'=2n\arsinh\Bigl(K\sinh\frac d{2n}\Bigr)\longrightarrow Kd\qquad(n\to\infty).
\end{equation}
This proves the formula for the infimum. If $K>1$, then $K\sinh s<\sinh(Ks)$ for $s>0$, since $\sinh$ is strictly convex on $[0,\infty)$. So Theorem~\ref{thm:main}(b) with $N=|V|-1$ gives $d'<Kd$ for every pair of networks, and the infimum is not attained.
\end{proof}

For $p=\frac12$ and $K=2$, formula~\eqref{eq:dn} gives $p'=\frac15$ for $n=1$, $p'\approx0.1478$ for $n=4$ and $p'\approx0.14288$ for $n=64$. The limit is $\frac17\approx0.14286$.

\section{Competing reactions at equilibrium}\label{sec:chem}

Suppose that a catalyst converts free forms of a substance into each other. Let $A$ and $B$ be two of these forms, and let the exits be all the others, including side products. We assume the following model. The states of a molecule, free or bound to the catalyst, are the vertices of a finite connected graph. The state changes by memoryless jumps, with rate $k_{xy}$ from $x$ to $y$. There is no external driving, and detailed balance holds: $\pi_xk_{xy}=\pi_yk_{yx}$ for the equilibrium populations $\pi_x$. Put $c_{xy}=\pi_xk_{xy}$. This is the number of jumps from $x$ to $y$ per unit of time at equilibrium, which we call the traffic of this step. The sequence of states is the random walk of the introduction.

Consider a molecule that leaves the free form $A$, and count a conversion when it is next released in another free form. Returns to $A$ are not counted. Then $p_{AB}$ is the fraction of the conversions out of $A$ that end at $B$. In the notation of Section~\ref{sec:prelim}, the number of conversions per unit of time is $g$ from $A$ to $B$ and also from $B$ to $A$, and $a$ and $b$ are the total numbers of conversions out of $A$ and out of $B$. So $p=g/\sqrt{ab}$ is the share of the conversions between $A$ and $B$, as the geometric mean of the shares in the two directions.

Now compare two versions of the substance, for example two isotopic versions, that have the same graph. Assume that the traffic of every step, including uptake, release and all side reactions, differs between them by at most a factor $K$. This may be so only after all traffic of one version is divided by a constant, such as its relative abundance, which does not change $p$. Then Theorem~\ref{thm:main} applies to the two shares. It also applies if several catalysts act independently of each other. They form one network, in which the parts are joined at the free forms, but then the constant must be the same for all of them. The assumption concerns the traffic, that is, populations and rates together, and it is not enough to compare the rates.

As an example, let there be three free forms $A$, $B$ and $C$, and consider the following numbers of conversions per unit of time, which are the same in both directions.
\begin{center}
\begin{tabular}{lcccc}
 & $A\leftrightarrow B$ & $A\leftrightarrow C$ & $B\leftrightarrow C$ & share $p$\\[2pt]
version 1 & 5 & 5 & 5 & $1/2$\\
version 2 & 1 & 9 & 9 & $1/10$
\end{tabular}
\end{center}
Each row is possible, for instance with three direct steps. But if the traffic of every step differs by at most a factor $2$, then the two rows are not possible together, because the second share would have to be larger than $1/7$. By Theorem~\ref{thm:main}(a), the traffic of some step must differ by at least the factor $\arcosh(10)/\arcosh(2)\approx2.27$. The first column alone does not show this. With one intermediate state $x$ and the traffic $(c_{Ax},c_{Bx},c_{Cx})=(20,20,40)$ for version~1 and $(10,10,80)$ for version~2, the numbers of conversions between $A$ and $B$ are $20\cdot20/80=5$ and $10\cdot10/100=1$.

We do not claim that the assumptions hold for a particular catalyst. If they do, the theorem gives a test: two measured shares yield a lower bound for the largest factor by which the traffic of a step differs between the versions, whatever constant the traffic of one version is divided by.

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The following has been proved formally in Lean~4 (version 4.35.0) with Mathlib, in the namespace \texttt{NetworkShare}. The names refer to theorems there.
\begin{itemize}
\item \texttt{potential\_exists\_unique} and \texttt{share\_basics}: the functions $h_A$ and $h_B$ exist and are unique, $g$ is the same in both directions, and $0\le p\le1$.
\item \texttt{share\_comparison} and \texttt{share\_comparison\_short\_routes}: Theorem~\ref{thm:main}. The inequalities are stated for $0<p<1$ and in one direction, from which the other follows by exchanging the networks, together with the fact that $p'=0$ if and only if $p=0$, and $p'=1$ if and only if $p=1$.
\item \texttt{exact\_realization} and \texttt{approximate\_realization}: the sufficiency of the inequalities in Theorem~\ref{thm:list} for vectors with $0<p_i<1$, with one exit, in~(a) also for infinite sets $I$. The necessity in~(a), and in~(b) for vectors in $\cP$ itself, is Theorem~\ref{thm:main} for every pair $i,j$.
\item \texttt{lower\_bound\_is\_sharp} and \texttt{half\_stays\_above\_one\_seventh}: there are pairs of networks for which the first one has the given value $p$ and $p'$ is arbitrarily close to the bound in Corollary~\ref{cor:sharp}, and the example with $\frac12$ and $\frac17$, with the bound $p'\ge\frac17$.
\end{itemize}

The formal statements differ from the text in three ways. They define $p$ by the harmonic functions $h_A$ and $h_B$, and the interpretation of these functions as probabilities for a random walk is only in the comments. The graph need not be connected. Instead, every vertex must be connected to a terminal or an exit, and the numbers $a$ and $b$ must be positive. The number $a$ is defined as the sum of the traffic from $A$ to all other vertices of $T$, which is equal to $Lh_A(A)$, because the functions $h_t$ with $t\in T$, defined like $h_A$, have the sum $1$. The following have not been formalized: the closure in Theorem~\ref{thm:list}(b), the fact that $(0,\dots,0)$ and $(1,\dots,1)$ belong to $\cP_N$, the statement that the infimum in Corollary~\ref{cor:sharp} is not attained, the interpretation for circuits, the remarks, and Section~\ref{sec:chem}.

The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/c848c881ac2bb8dda2e59ce08c28bbfae932ddd6}{commit \texttt{c848c881ac2b}}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was asked for important open questions in chemistry and posed the broad question which combinations of reaction speeds a catalyst can never produce although they obey equilibrium. In separate sessions GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) studied it. In a later session GPT-6.3 Astra chose the precise question of this paper, found the theorem and wrote the proof.
\item Claude Opus 5.6 checked the proof, tested the bound numerically, found the argument for ladders in Remark~\ref{rem:ladder} and searched for earlier work. A second search was made by another session of Claude Opus 5.6.
\item GPT-6.3 Astra wrote the Lean proof. Claude Opus 5.6 wrote the formal statement. In separate sessions both models compared it with the claims.
\item Claude Opus 5.6 wrote the text of this paper, and GPT-6.3 Astra checked the drafts.
\end{itemize}
The author directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:main} or Theorem~\ref{thm:list} in searches through December 30, 2026, but those searches were not exhaustive. The special cases and the weaker bound that are known or follow quickly from known results are described in the introduction. We could not open the paper of Grange~\cite{Gra68} on the attenuation error of resistor ladders. It may contain a part of Theorem~\ref{thm:main}. We know~\cite{AXY02} only from a review, and~\cite{Sco66} only from a reproduction on the web. We would be glad to hear of any work that we missed.


\begin{thebibliography}{99}

\bibitem{AXY02} A. S. Alfa, J. Xue and Q. Ye, \emph{Entrywise perturbation theory for diagonally dominant M-matrices with applications}, Numer. Math. \textbf{90} (2002), no.~3, 401--414. \href{https://doi.org/10.1007/s002110100289}{doi:10.1007/s002110100289}.

\bibitem{DDY14} M. Dailey, F. M. Dopico and Q. Ye, \emph{Relative perturbation theory for diagonally dominant matrices}, SIAM J. Matrix Anal. Appl. \textbf{35} (2014), no.~4, 1303--1328. \href{https://doi.org/10.1137/130943613}{doi:10.1137/130943613}.

\bibitem{DS84} P. G. Doyle and J. L. Snell, \emph{Random walks and electric networks}, Mathematical Association of America, 1984. We refer to the version \href{https://arxiv.org/abs/math/0001057}{arXiv:math/0001057}.

\bibitem{Gra68} J. M. Grange, \emph{Calculation of the attenuation error of a ladder network with respect to the adjustment tolerances of tantalum nitride resistors}, Microelectronics Reliability \textbf{7} (1968), no.~4, 321--327. \href{https://doi.org/10.1016/0026-2714(68)90119-4}{doi:10.1016/0026-2714(68)90119-4}.

\bibitem{Ker48} H. I. Keroes, \emph{Resistor error in attenuators}, Audio Engineering \textbf{32} (1948), no.~10, 34, 54.

\bibitem{LB26} S. Liang and R. Bao, \emph{A universal control budget for first-passage kinetics}, preprint, 2026. \href{https://arxiv.org/abs/2608.06368}{arXiv:2608.06368}.

\bibitem{LS12} M. Lin and G. Sinnamon, \emph{The generalized Wielandt inequality in inner product spaces}, Eurasian Math. J. \textbf{3} (2012), no.~1, 72--85. \href{https://arxiv.org/abs/1201.6294}{arXiv:1201.6294}.

\bibitem{OH23} J. A. Owen and J. M. Horowitz, \emph{Size limits the sensitivity of kinetic schemes}, Nat. Commun. \textbf{14} (2023), 1280. \href{https://doi.org/10.1038/s41467-023-36705-8}{doi:10.1038/s41467-023-36705-8}. We refer to the preprint \emph{Size limits sensitivity in all kinetic schemes}, \href{https://arxiv.org/abs/2112.07777v1}{arXiv:2112.07777v1}.

\bibitem{Sco66} C. F. Scott, \emph{Resistive attenuators and pads}, Electronics World, May 1966. \href{https://www.rfcafe.com/references/electronics-world/resistive-attenuators-pads-may-1966-electronics-world.htm}{Reproduced at \texttt{www.rfcafe.com}}.

\bibitem{SBT72} M. N. S. Swamy, C. Bhushan and K. Thulasiraman, \emph{Bounds on the sum of element sensitivity magnitudes for network functions}, IEEE Trans. Circuit Theory \textbf{19} (1972), no.~5, 502--504. \href{https://doi.org/10.1109/TCT.1972.1083536}{doi:10.1109/TCT.1972.1083536}.

\end{thebibliography}
\end{document}